\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage[dvipsnames]{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Optimal unit inverse histories of the Collatz map: disjoint losses along winning prefixes},pdfauthor={Yi Ni}}
\usepackage[capitalise,nameinlink]{cleveref}

\DeclareUrlCommand\decl{\urlstyle{tt}}
\DeclareUrlCommand\file{\urlstyle{tt}}

\newif\ifeditmarks
\editmarksfalse

\newcommand{\litcheck}[1]{\ifeditmarks\textcolor{teal}{#1}\else#1\fi}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{problem}{Problem}{Problems}
\crefname{remark}{Remark}{Remarks}
\crefname{example}{Example}{Examples}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Ostar}{O^{*}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\dist}[1]{\lVert #1\rVert}
\newcommand{\fr}[1]{\{#1\}}
\newcommand{\st}[1]{\textsf{[#1]}}

\begin{document}

\title[Disjoint losses in optimal inverse histories]{Optimal unit inverse histories of the Collatz map: disjoint losses along winning prefixes}

\author{Yi Ni}
\address{Carnegie Mellon University (M.S.\ program in Electrical and Computer Engineering), Pittsburgh, PA, USA}
\email{yini@andrew.cmu.edu}

\date{Preprint, January 2027}

\subjclass[2020]{Primary 11B83; Secondary 11J71, 11Y55, 68V20}
\keywords{Collatz problem, $3x+1$ problem, inverse tree, optimal inverse histories, fractional parts of powers of rationals, Lean~4}

\begin{abstract}
For a positive integer $x$ prime to $6$ let $z_0=x$, $z_{i+1}=(3z_i+1)/2^{e_i}$ with $e_i=v_2(3z_i+1)$, and $S_n=e_0+\dots+e_{n-1}$. Among all histories of exactly $n$ odd steps that end at $z_n$ and pass only through integers prime to $6$, the start $x$ \emph{wins} if it minimises the source divided by $2$ to the power of the clock. A winning prefix may contain subsegments that lose the same comparison; let $D_n(x)$ be the largest number of pairwise disjoint losing subsegments. We ask whether $D_n(x)=O(\log x)$ over all winning lengths (problem~P). With Lean~4 formalizations that were rebuilt independently from source we prove: an arithmetic description of each greedily selected loss and an inequality bounding $D_n$ by the height drop along the prefix; a transfer of any bound on winning prefixes to all prefixes; a finite test of permanent winning at a point of a known cycle, analogous to a test of Y.~Wang; certificates showing that $703$ is the least start with $2^{L}>x$ at some winning length and that a constant in P would have to exceed $257/200$; splicing theorems showing that no finite window of exponents certifies permanent behaviour; and one-directional implications from pointwise finiteness of $D$ to statements on the fractional parts of $\xi(9/8)^n$ and $\xi(2187/2048)^n$ that are open as stated but known for short intervals, including a known open question and instances of a known conjecture, and to a statement of the same type for $\xi(19683/8192)^n$ that, as far as we found, is open. Two further bounds have paper proofs checked by one independent reader: outside an explicit decidable set with at most $7(441b+1)2^{0.951b}$ elements below $2^b$, every winning length is below $441b$; and a rational linear dependence among the $r+1$ columns of a Hankel matrix of the powers $2^{S_i}$, for some $r$ with $1\le r\le\min(n,h/19)$ where $h=\log_2(x+1)$, forces $n+2D_n<h+21r$. Problem~P, pointwise finiteness and the three fractional-part statements remain open, and nothing in this note bears on the Collatz conjecture.
\end{abstract}

\maketitle

% =====================================================================
\section{Introduction}\label{sec:intro}

Let $\Ostar=\{x\in\N:\gcd(x,6)=1\}$. For odd $x$ put $e(x)=v_2(3x+1)$ and $U(x)=(3x+1)/2^{e(x)}$. Starting from $x\in\Ostar$, write $z_i=U^i(x)$, $e_i=e(z_i)$ and $S_n=\sum_{i<n}e_i$. The map $U$ takes odd numbers into $\Ostar$, so the inverse tree of $U$ restricted to $\Ostar$ contains, for every $y\in\Ostar$ and every $n\ge1$, infinitely many histories of exactly $n$ odd steps ending at $y$. Following the optimal-history framework of Wang~\cite{Wang2026Hexagon}, we compare these histories by a cost. Here the cost of a history from $t$ with total exponent $s$ is $t/2^s$, histories have \emph{exact} odd depth, and all their points lie in $\Ostar$; the least-cost history is unique, and its source is the \emph{winner}. The start $x$ \emph{wins at length $n$} if it is the winner for $z_n$ at depth $n$. \litcheck{Wang~\cite{Wang2026Hexagon} works with all odd sources and with histories of at most $n$ steps; he calls a start that wins at every depth a permanent winner, and the argument of~\cite[Prop.~2.3]{Wang2026Hexagon} shows that a start which loses once never wins again.} The same argument applies verbatim in our variant (\cref{lem:lost}).

A winning prefix $[0,n)$ may contain subsegments $[p,q)$ on which $z_p$ is \emph{not} the winner for $z_q$ at depth $q-p$. We call these losing segments and let $D_n(x)$ be the largest number of pairwise disjoint losing segments of $[0,n)$. Put $h(x)=\log_2(x+1)$ and $D_*(x)=\sup D_n(x)$ over the lengths $n$ at which $x$ wins. Since a start that loses never wins again, $D_*(x)$ is finite unless $x$ wins at every length.

\begin{problem}[P]\label{prob:P}
Is there an absolute constant $C$ with $D_*(x)\le C\,h(x)$ for every $x\in\Ostar$?
\end{problem}

\Cref{thm:orbit} below shows that the weaker statement ``$D_*(x)<\infty$ for every $x$'' is equivalent to the statement that every orbit of $U$ on $\Ostar$ eventually wins all of its finite subsegments. We do not solve P, nor this weaker statement. This note collects what we can prove about the loss count $D$: structural facts, a transfer theorem, a finite test on known cycles, two unconditional bounds of restricted scope, certificates that refute strengthened forms of P, obstructions for methods based on finite windows, and implications from P to open statements on fractional parts of powers of rationals.

\subsection{Results}\label{sec:results}
Each result carries one of the following labels; \cref{sec:status} explains them.

\begin{itemize}[leftmargin=2em]
\item \st{Lean}: statement and proof are formalized in Lean~4, and the formal development was rebuilt from source by a reviewer who took no part in writing it.
\item \st{Paper, reviewed}: a complete proof is given in this note and was checked line by line by one independent reader; it is not formalized.
\item \st{Computation}: a program result; its checking status is stated with it.
\end{itemize}

\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=3em]
\item \emph{Structure of a loss} \st{Lean}. The greedy selection from the right attains $D_n$. Each selected segment has $z_p=2^dt+c$ with $d\ge2$, $c$ odd and $0<3c<2^d$, where $t$ is the winner replacing $z_p$; hence $2D_n\le L_n\le S_n-n$, where $L_n=\sum d$ (\cref{thm:cut}).
\item \emph{Product inequality} \st{Lean} for the outer chain, \st{Paper, reviewed} for the intermediate product. For a winning length with endpoint $y$,
\[
\frac{y+1}{(3/2)^n(x+1)}\le\Bigl(\frac4{15}\Bigr)^{L_n/2}\le\Bigl(\frac4{15}\Bigr)^{D_n}\qquad(\text{\cref{thm:product}}).
\]
\item \emph{Transfer} \st{Lean}. A bound $B(v)$ on $D$ over the winning prefixes of every $v$ yields the explicit bound $k\le1+\sum_{v<R(x)}(B(v)+1)\min(1,(6x+2)/v)$ on the number of disjoint losing segments of \emph{every} prefix of the orbit of $x$, winning or not (\cref{thm:transfer}). The pointwise finiteness of $D_*$ is equivalent to every orbit being eventually all-winning (\cref{thm:orbit}, \st{Paper, reviewed}).
\item \emph{Known cycles} \st{Lean; last clause with \cref{lem:lost}}. If $U^py=y$ and $3y\le2^b$, then $y$ wins at every length if and only if it wins at length $6py(p+b+4)$; if it does not, some start $x\ne y$ wins at every length and has $D_*(x)=\infty$ (\cref{thm:cycle}).
\item \emph{Certificates} \st{Lean}, recomputed independently. $703$ wins at length $49$ with $D=5$, $L=10$, so $2^L>x$, and no smaller unit has $2^{L_n}>x$ at any winning length; $156977263$ wins at length $256$ with $D=35$, $L=82$, so P would need $C>257/200$ and the bound $L_n\le3h(x)$ fails; the weight $L_n$ is not monotone in the winning length (\cref{sec:certificates}).
\item \emph{Finite windows} \st{Lean}. Every finite concatenation of the exponent blocks $1$, $12$ and $111213$ is realised (a standard fact with a paper proof, \cref{lem:realise}), and every realisation wins with exactly $D=k$ and $L=2k$, where $k$ is the number of blocks $111213$ (the case $k=0$ follows from work of Weaver~\cite{rStation1}); two seven-step blocks splice in the same way; and every finite exponent word occurs as a suffix of a winning history (\cref{sec:splicing}).
\item \emph{Two unconditional bounds} \st{Paper, reviewed}. Outside an explicit decidable set $\mathcal E$ with at most $7(441b+1)2^{0.951b}$ elements below $2^b$, every winning length is below $441b(x)$, where $b(x)$ is the bit length; every permanent winner lies in $\mathcal E$ (\cref{thm:D}). If the columns of $(2^{S_{i+j}})_{0\le i\le n-r,\,0\le j\le r}$ are linearly dependent over $\Q$ for some $1\le r\le\min(n,h/19)$, then $n+2D_n<h+21r$ (\cref{thm:K}).
\item \emph{One-directional consequences} \st{Lean}. If $D_*$ is finite everywhere, then the number of single-step losses is bounded for each start (condition S1). Condition S1 implies that no $\xi\ne0$ has $\dist{\xi(9/8)^n}\le1/9$ for all $n$, together with interval and arc statements for $9/8$ and $2187/2048$; pointwise finiteness implies that no $\xi>0$ keeps $\fr{\xi(19683/8192)^n}$ in $[10692/11491,10693/11491]$ (\cref{sec:consequences}). The statement on $\dist{\xi(9/8)^n}$ is Question~A of~\cite{ElJaouhari368}, and the interval and arc statements for $9/8$ and $2187/2048$ contain instances of~\cite[Conj.~1.4]{AEV2025}; all of them are open as stated (their sub-cases with interval length at most $1/p$ are known unconditionally~\cite{FLP1995,Dubickas2009}, as are, for $2187/2048$, arcs centred at an integer of length less than $2p/(p^2+q^2)$~\cite[Thm.~2]{ElJaouhari368}), and what we add is the implication; the band for $19683/8192$ is not of the form $[0,1/q)$, its length lies in a range that the results we found do not settle, and we found no source that poses it.
\end{enumerate}
Two further statements appear as remarks with their partial status: a source-swap family showing that $D_*(x)$ is not controlled by $D_*$ of the last replacing source (\cref{rem:E}; checked only for small parameters), and a positive \emph{rational} start that wins every prefix with unboundedly many losses (\cref{rem:rational}; a control, not an integer counterexample). Open problems are listed in \cref{sec:open}.

\subsection{Relation to prior work}\label{sec:prior}
\litcheck{The framework of optimal inverse histories, permanent winners, the fact that a losing start never wins again, and a finite test of permanent winning on a known cycle are due to Wang~\cite[definitions, Prop.~2.3, Thm.~6.2]{Wang2026Hexagon}, in a setting with all odd sources and histories of at most $n$ steps. \Cref{thm:cycle} is the analogue of~\cite[Thm.~6.2]{Wang2026Hexagon} for exact depth and unit sources, so it is only partly ours. \Cref{thm:D} is partly covered by~\cite[Thms.~1.1--1.2]{Wang2026Records}, which prove a density-zero statement with a sharper exponent for Wang's record starts; what we add is an explicit decidable set with explicit constants and a uniform length bound outside it. The method and the shape of \cref{thm:K} (a linear recurrence of order $r$ bounds the length by $\log x+O(r)$) are partly covered by~\cite[Thms.~1.1, 1.4, 1.5, Cor.~1.6]{Wang2026Hankel}, by Weaver~\cite{rStation106} and by~\cite[Thm.~3]{rStation482}, where, for $N\ge d(d+1)/2$ and $2^{N-d}>(9/2)^dx+6^d/3$, rank less than $d+1$ of the Hankel matrix $(3^{-q_{i+t}})_{0\le i\le d,\,0\le t\le N-d}$ of the odd-step multipliers of a start $x$ over $N$ shortcut steps forces the orbit to be periodic from step $d$ on; those results use different matrices and do not count losses. The case $k=0$ of \cref{thm:tiles} (the loss-free words over $\{1,2\}$ without adjacent $2$s) follows from Weaver's block lemma~\cite[Lemma~1]{rStation1} and the proof of~\cite[Thm.~2]{rStation1}, and our formal invariant for the blocks $1$ and $12$ is that lemma; of \cref{sec:splicing} only the splicing with the block $W$ and its exact loss counts, the seven-step blocks, the embedding theorem, the clause on a wider class of walks and the formal proofs go beyond~\cite{rStation1}. The targets for $9/8$ and $2187/2048$ in \cref{sec:consequences} are Question~A (window $1/9$) of El~Jaouhari~\cite{ElJaouhari368} and statements that contain instances of~\cite[Conj.~1.4]{AEV2025}; the $19683/8192$ band is not of the form $[0,1/q)$, and we found no source that poses it (\cref{thm:ribbon}).} The remaining statements, in the form given here, were not found in the sources checked on 2027-01-03; this does not mean that they are new.

\subsection{Status of verification}\label{sec:status}
The Lean development consists of $84$ modules and uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} (of the $139$ declarations whose axioms the rebuild printed one by one, twelve use \texttt{propext} alone). A reviewer who had not taken part rebuilt every module from source with Lean~4.36.0 and the pinned Mathlib, audited the axioms of all $7443$ constants, replayed all modules in the kernel with \texttt{leanchecker}, compared the formal statements with the paper statements, and recomputed every numerical certificate with programs written from the definitions alone (\cref{sec:repro}). The same reviewer checked the paper proofs of \cref{thm:D,thm:K,thm:orbit} and of the intermediate product in \cref{thm:product} line by line. \Cref{tab:lean} lists the Lean declaration for every formal statement. In a second reading the same reviewer rechecked line by line the proofs that were rewritten or completed for this note, namely those of \cref{prop:winner}, \cref{lem:adjacent}, \cref{lem:realise}, \cref{thm:cut,thm:product,thm:transfer,thm:cycle,thm:D,thm:K} and \cref{thm:nine}(a). This reviewer also wrote the programs of \cref{sec:repro} and carried out the Lean rebuild, and some corrections made after the second reading use wording that the reviewer proposed; so all of these checks come from one reader. In a final reading the same reviewer read the whole text once more and rechecked line by line every passage changed since the second reading. A second reviewer, who took no part in the results, the text or the checks above, reviewed the release for status, attribution and consistency and spot-checked four of the corrected arguments (the case $t=5$ in the proof of \cref{thm:product}, the parent $(u-1)/4$ in the proof of \cref{thm:nine}(a), the congruence modulo $16$ after \cref{thm:tiles}, and the range of $\delta$ in the proof of \cref{thm:D}). Neither the note nor the formalization has been refereed.

\subsection{Organisation}
\Cref{sec:setting} fixes definitions. \Cref{sec:cut} treats a single loss and the product inequality, \cref{sec:transfer} the transfer theorem, \cref{sec:cycle} known cycles, \cref{sec:certificates} the certificates, \cref{sec:splicing} the splicing theorems, \cref{sec:DK} the two unconditional bounds, and \cref{sec:consequences} the fractional-part consequences. \Cref{sec:remarks} contains the two partly checked remarks, \cref{sec:open} the open problems, and \cref{sec:repro} the formal and computational material.

% =====================================================================
\section{Setting}\label{sec:setting}

\subsection{Maps, clocks and histories}
For odd $x$ we have $2^{e(x)}U(x)=3x+1\equiv1\pmod3$, so $U(x)$ is odd and prime to $3$. We also use the shortcut map $T(x)=x/2$ for even $x$ and $T(x)=(3x+1)/2$ for odd $x$, and write $o_k(u)$ for the number of odd integers among $u,Tu,\dots,T^{k-1}u$. One step of $U$ from $u$ is $e(u)$ steps of $T$, exactly one of them from an odd number.

For $x\in\Ostar$ the \emph{odd clock} counts applications of $U$ and the \emph{short clock} $S_n=S_n(x)$ counts the corresponding steps of $T$. The input of a step is counted and the final point is not; the empty history has both clocks $0$. We continue through $1$: $U(1)=1$ and $e(1)=2$.

\begin{definition}[unit histories]\label{def:history}
A \emph{unit history of depth $n$ from $t$ to $y$ with clock $s$} is a sequence $t=u_0,u_1,\dots,u_n=y$ in $\Ostar$ with $u_{i+1}=U(u_i)$ and $s=\sum_{i<n}e(u_i)$. Its \emph{cost} is $t/2^s$. (In Lean, \decl{History n t y s} asks for $3u_i+1=2^{a_i}u_{i+1}$ with $a_i>0$ and all $u_i\in\Ostar$; since $u_{i+1}$ is odd, $a_i=e(u_i)$.)
\end{definition}

Because $2^{e(u)}U(u)/(3u)=1+1/(3u)$, a history as above satisfies
\begin{equation}\label{eq:gain}
\frac{2^s y}{3^n t}=\prod_{i<n}\Bigl(1+\frac1{3u_i}\Bigr).
\end{equation}
For fixed $y$ and $n$, minimising the cost is the same as maximising this product, the \emph{gain}. Inverting the steps one at a time gives a second formula. Let $\tau_i$ be the clock of the last $i$ steps, $\tau_i=\sum_{n-i\le j<n}e(u_j)$. Since $u_j/2^{\tau_{n-j}}=u_{j+1}/(3\cdot2^{\tau_{n-j-1}})-1/(3\cdot2^{\tau_{n-j}})$,
\begin{equation}\label{eq:cost}
\frac{t}{2^s}=\frac{y}{3^n}-\sum_{i=1}^{n}\frac{1}{3^{\,n+1-i}\,2^{\tau_i}} .
\end{equation}
Every $w\in\Ostar$ has parents in $\Ostar$: $(2^aw-1)/3$ lies in $\Ostar$ exactly when $2^aw\equiv4$ or $7\pmod9$, and since $2$ generates $(\Z/9\Z)^\times$ such $a$ exist in every block of six consecutive integers. We call such $a$ \emph{legal} for $w$. The least legal exponent depends on $w\bmod9$:
\begin{equation}\label{eq:legal}
w\equiv1,2,4,5,7,8\pmod 9\ \Longrightarrow\ a_{\min}(w)=2,1,2,3,4,1 .
\end{equation}

\begin{proposition}[winners; existence: Lean \decl{existsBest}]\label{prop:winner}
For every $y\in\Ostar$ and $n\ge0$ there is exactly one unit history of depth $n$ ending at $y$ of least cost.
\end{proposition}

\begin{proof}
If $t/2^s=t'/2^{s'}$ with $t,t'$ odd, then $s=s'$ and $t=t'$, and a history is determined by its start; this gives uniqueness. For existence, by~\eqref{eq:cost} we must maximise $F=\sum_{i=1}^n3^{-(n+1-i)}2^{-\tau_i}$ over histories ending at $y$, where $0<\tau_1<\dots<\tau_n$. Histories exist because parents exist. Let $M$ be the supremum of $F$ and take histories with $F\to M$. After passing to a subsequence there is $m\in\{1,\dots,n+1\}$ such that $\tau_i$ is eventually constant for $i<m$ and $\tau_m\to\infty$ if $m\le n$ (then $\tau_i\to\infty$ for all $i\ge m$). If $m=n+1$ all exponents are eventually fixed, so the histories are eventually one history, which attains $M$. If $m\le n$, the last $m-1$ steps are eventually fixed, with first point $w$, say, and $M=\sum_{i<m}3^{-(n+1-i)}2^{-\tau_i}$. Any unit history of depth $n-m+1$ ending at $w$, followed by these $m-1$ steps, has $F>M$, a contradiction.
\end{proof}

We write $X_n(y)$ for the source of this history, the \emph{winner}, and $V_n(y)$ for its clock; $X_0(y)=y$ and $V_0(y)=0$. A start $x\in\Ostar$ \emph{wins at length $n$} if $X_n(z_n)=x$. In Lean, \decl{Lower n y u v} states that $u/2^v\le t/2^s$ for every history of depth $n$ from $t$ to $y$ with clock $s$, so $x$ wins at length $n$ if and only if \decl{History n x z_n S_n} and \decl{Lower n z_n x S_n} hold.

\begin{lemma}[adjacent layers; (a): Lean \decl{adjacent}]\label{lem:adjacent}
Let $y\in\Ostar$ and $n\ge0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For every unit history of depth $n$ from $x$ to $y$ with clock $s$, the winner $(u,v)=(X_{n+1}(y),V_{n+1}(y))$ satisfies $3u\,2^s<x\,2^v$.
\item With $(u',v')=(X_n(y),V_n(y))$ and $\delta=v-v'$, one has $3u<2^{\delta}u'\le3u+1$ in $\Q$, and $\delta\le4$.
\item $n\le V_n(y)\le4n$. If $x$ wins at length $n$, then $S_n(x)\le2n+\log_2(x/z_n)\le 2n+\log_2x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $a$ be legal for $x$ and $t=(2^ax-1)/3$. Then $t$ followed by the given history is a history of depth $n+1$ to $y$ with cost $t/2^{a+s}=x/(3\cdot2^s)-1/(3\cdot2^{a+s})<x/(3\cdot2^s)$. The winner has cost at most this.

(b) The upper inequality is (a) applied to $(u',v')$. For the lower one, let $z=U(u)$ and $a=e(u)$; then $z$ starts a history of depth $n$ to $y$ with clock $v-a$, so $z/2^{v-a}\ge u'/2^{v'}$, that is, $(3u+1)/2^v\ge u'/2^{v'}$. If $\delta\le0$ there is nothing more to prove. If $\delta\ge1$, the integer $2^\delta u'$ lies in $(3u,3u+1]$, so $3u+1=2^\delta u'$: the winner $u$ is the parent of $u'$ with exponent $\delta$, and its cost is $u'/(3\cdot2^{v'})-1/(3\cdot2^{v'+\delta})$. The parent of $u'$ with the least legal exponent gives a history of the same depth with cost $u'/(3\cdot2^{v'})-1/(3\cdot2^{v'+a_{\min}(u')})$, so optimality forces $\delta=a_{\min}(u')\le4$ by~\eqref{eq:legal}.

(c) Each exponent is at least $1$, and (b) gives $V_k-V_{k-1}\le4$. If $x$ wins at length $n$, put $y=z_n$ and $X_k=X_k(y)$. By (b), $2^{V_k-V_{k-1}}\le(3X_k+1)/X_{k-1}$ for $1\le k\le n$; multiplying,
$2^{V_n}\le(X_n/X_0)\prod_{k=1}^n(3+1/X_k)\le(x/y)\,4^n$, and $V_n=S_n(x)$.
\end{proof}

\begin{lemma}[a loss persists]\label{lem:lost}
Let $[p,q)$ be a segment of the orbit of $x\in\Ostar$ with $X_{q-p}(z_q)\ne z_p$. Then $X_{q'-p}(z_{q'})\ne z_p$ for every $q'\ge q$. In particular the lengths at which $x$ wins form an initial segment of $\N$.
\end{lemma}

\begin{proof}
If $t$ beats $z_p$ at depth $q-p$ for the endpoint $z_q$, then $t$ followed by $z_q,\dots,z_{q'}$ beats $z_p,\dots,z_{q'}$, because both costs are divided by the same power $2^{S_{q'}-S_q}$. This is the argument of~\cite[Prop.~2.3]{Wang2026Hexagon}.
\end{proof}

\subsection{Losses and packings}
\begin{definition}\label{def:loss}
Let $x\in\Ostar$ and $n\ge0$. A \emph{segment} of the prefix $[0,n)$ is a half-open interval $[p,q)$ with $0\le p<q\le n$; it is \emph{losing} if $X_{q-p}(z_q)\ne z_p$ (Lean \decl{Worse}). Segments are \emph{disjoint} if they are disjoint as intervals; touching is allowed. A \emph{packing} of size $k$ is a family of $k$ pairwise disjoint losing segments (Lean \decl{Pack n x z_n S_n k}), and $D_n(x)$ is the largest size of a packing of $[0,n)$. A \emph{single-step loss} is a losing segment $[i,i+1)$; it occurs exactly when $e_i>a_{\min}(z_{i+1})$, since the cost $(2^az-1)/(3\cdot2^a)$ of a parent of $z$ decreases as the exponent $a$ decreases.
\end{definition}

\begin{definition}[greedy selection]\label{def:greedy}
On a prefix $[0,n)$, winning or not, put $q=n$ and repeat: if some losing segment $[p,q)$ ends at $q$, take the largest such $p$, record the \emph{cut} $[p,q)$ with weight $d=(S_q-S_p)-V_{q-p}(z_q)$, and replace $q$ by $p$; otherwise stop. Let $k$ be the number of cuts and $L_n(x)=\sum d$ the total weight. (Lean \decl{Greedy n x z_n S_n k L}; the stopping condition is \decl{Clear}, which states that every segment ending at the current $q$ wins.)
\end{definition}

\begin{proposition}[Lean \decl{Greedy.canonical}]\label{prop:greedy}
The greedy selection is uniquely determined, its number of cuts equals $D_n(x)$, and $2D_n\le L_n\le S_n-n$.
\end{proposition}

\begin{proof}
Uniqueness is clear. By \cref{lem:lost}, if $[p,q'')$ loses and $q''\le q$, then $[p,q)$ loses; hence the largest left end $p^*$ of a losing segment contained in $[0,q)$ is attained by a segment ending at $q$, and it is the greedy choice. In any packing of $[0,q)$ the segment with the largest left end starts at or before $p^*$, and all other segments lie in $[0,p^*)$. By induction on $q$ the greedy selection is a largest packing. The inequalities are proved in \cref{thm:cut}.
\end{proof}

We put $D_*(x)=\sup D_n(x)$ and $L_*(x)=\sup L_n(x)$, the suprema taken over the lengths $n\ge0$ at which $x$ wins. A start is a \emph{permanent winner} if it wins at every length; by \cref{lem:lost}, $D_*(x)<\infty$ for every other start. The start $1$ is a permanent winner with $D_*(1)=0$: by~\eqref{eq:gain} every input contributes a factor at most $4/3$, with equality only for the input $1$, so the winner at the endpoint $1$ is always $1$.

\begin{definition}[hypotheses]\label{def:hyp}
\emph{LocalBound} (pointwise finiteness) is the statement that $D_*(x)<\infty$ for every $x\in\Ostar$ (Lean \decl{Ribbon.LocalBound}). \emph{S1} is the statement that for every $x\in\Ostar$ the number of single-step losses in the winning prefixes of $x$ is bounded (Lean \decl{Phase.SingleBound}, with the count \decl{Phase.Singles}). Problem~P implies LocalBound trivially, and LocalBound implies S1 (\cref{thm:fromLocal}).
\end{definition}

% =====================================================================
\section{A single loss and the product inequality}\label{sec:cut}

\begin{theorem}[per-cut arithmetic; Lean \decl{cutArithmetic}, \decl{Greedy.bounds}]\label{thm:cut}
Let $[p,q)$ be a greedy cut of a prefix of the orbit of $x\in\Ostar$, let $u=z_p$, and let $t=X_{q-p}(z_q)$ with clock $V_{q-p}(z_q)$. Then the weight satisfies $d\ge2$, and
\[
u=2^dt+c,\qquad c\ \text{odd},\qquad 0<3c<2^d .
\]
Consequently $2D_n\le L_n\le S_n-n$ for every prefix.
\end{theorem}

\begin{proof}
Put $z=z_{p+1}$, $a=e_p$, $j=q-p-1$ and $s=S_q-S_{p+1}$, so that $3u+1=2^az$, and let $v=V_{j+1}(z_q)$. Since the cut was chosen with the largest left end, the segment $[p+1,q)$ wins, so $z$ is the winner at depth $j$ for $z_q$. By \cref{lem:adjacent}(b) at depth $j$, $3t\,2^{s}<z\,2^{v}\le(3t+1)2^s$, that is, with $d=a+s-v$,
\[
3t\,2^d<3u+1\le(3t+1)2^d ,
\]
and the segment loses, $t\,2^{a+s}<u\,2^v$, that is, $t\,2^d<u$. The right inequality and $t2^d<u$ give $3u+1\le3t2^d+2^d<3u+2^d$, so $d\ge1$. Put $c=u-2^dt>0$; it is odd because $u$ is odd and $d\ge1$. The right inequality reads $3c+1\le2^d$, so $3c<2^d$, and $c\ge1$ forces $d\ge2$.

Summing over the cuts, $L_n\ge2D_n$ by \cref{prop:greedy}. The cuts are disjoint, each contributes $d=(S_q-S_p)-V_{q-p}(z_q)\le(S_q-S_p)-(q-p)$ by \cref{lem:adjacent}(c), and every step outside the cuts contributes $e_i-1\ge0$ to $S_n-n$.
\end{proof}

\begin{theorem}[product inequality; Lean \decl{Greedy.height} for the outer inequality]\label{thm:product}
Let $x\in\Ostar$ win at length $n$ with endpoint $y=z_n$, and let $[p_i,q_i)$ be the greedy cuts, with $z_{p_i}=2^{d_i}t_i+c_i$ as in \cref{thm:cut}. Then
\begin{equation}\label{eq:product}
\frac{y+1}{(3/2)^n(x+1)}\ \le\ \prod_i\frac{t_i+1}{2^{d_i}t_i+c_i+1}\ \le\ \Bigl(\frac4{15}\Bigr)^{L_n/2}\ \le\ \Bigl(\frac4{15}\Bigr)^{D_n}.
\end{equation}
In particular $D_n\log_2(15/4)\le h(x)+n\log_2(3/2)-\log_2(y+1)$.
\end{theorem}

The formal statement is the squared integer form $(2^n(y+1))^2\,15^{L}\le(3^n(x+1))^2\,4^{L}$ of the outer inequality. The intermediate product is proved on paper only.

\begin{proof}
For odd $z$, $U(z)+1\le(3z+1)/2+1=\frac32(z+1)$. Split $[0,n)$ into the cuts and the single steps outside them. For a step $[i,i+1)$ outside the cuts, $(z_{i+1}+1)/(\frac32(z_i+1))\le1$. For a cut $[p,q)$ with winner $t$, the history of $t$ reaches $z_q$ in $q-p$ steps, so $(z_q+1)\le(3/2)^{q-p}(t+1)$ and
\[
\frac{z_q+1}{(3/2)^{q-p}(z_p+1)}\le\frac{t+1}{2^dt+c+1}.
\]
Multiplying over the pieces gives the first inequality of~\eqref{eq:product}.

For the second we show $(t+1)/(2^dt+c+1)\le(4/15)^{d/2}$ for each cut. First, $t\ge7$. Indeed $t\in\Ostar$; if $t=1$ or $t=5$, then $z_q=U^{q-p}(t)=1$ (note $U(5)=1$), so $y=1$; the winner at the endpoint $1$ is $1$, so $x=1$; then $z_p=z_q=1$ and $X_{q-p}(1)=1=z_p$, so $[p,q)$ does not lose, a contradiction. As $c\ge1$, the left side is at most $f_d(t)=(t+1)/(2^dt+2)$, which decreases in $t$.
\begin{itemize}[leftmargin=2em]
\item $d=2$: $f_2(t)\le4/15$ is $15t+15\le16t+8$, true for $t\ge7$.
\item $d=3$: here $c=1$ and $u=8t+1$; $t=7$ would give $u=57$, divisible by $3$, so $t\ge11$, and $f_3(11)^2=(2/15)^2=60/3375\le64/3375=(4/15)^3$.
\item $d=4$: $f_4(7)=8/114<16/225=(4/15)^2$.
\item $d\ge5$: $f_d(t)\le(t+1)/(2^dt)\le\frac87\,2^{-d}$, and $\frac87\,2^{-d}\le(4/15)^{d/2}$ is equivalent to $(8/7)^2\le(16/15)^d$, true for $d\ge5$ since $(16/15)^5>1.38>64/49$.
\end{itemize}
Multiplying over the cuts gives $(4/15)^{L_n/2}$, and $L_n\ge2D_n$ gives the last inequality.
\end{proof}

\begin{remark}
The term $n\log_2(3/2)$ can be much larger than $h(x)$, which is the gap between \cref{thm:product} and problem~P. The intermediate product was also checked numerically on all $6667$ winning pairs $(x,n)$ with $x<3000$, $1\le n\le60$, and on the rows of \cref{tab:certs} other than $(52805161,12)$ (\cref{sec:repro}).
\end{remark}

% =====================================================================
\section{Transfer from winning prefixes to all prefixes}\label{sec:transfer}

For an arbitrary prefix $[0,n)$ of the orbit of $x$, winning or not, packings and their sizes are defined as in \cref{def:loss}.

\begin{theorem}[transfer; Lean \decl{Phase.WinnerCap.weighted}, \decl{Phase.WinnerCap.general}, \decl{Phase.cap_equivalence}]\label{thm:transfer}
Let $B:\N\to\N$ satisfy $D_m(v)\le B(v)$ for every $v\in\Ostar$ and every length $m$ at which $v$ wins. For $x\in\Ostar$ put
\[
J(x)=32\bigl(1+\floor{\log_2(7936(3x+1))}\bigr),\qquad R(x)=32^{J(x)} .
\]
Then every packing of every prefix of the orbit of $x$ has size
\begin{equation}\label{eq:transfer}
k\ \le\ 1+\sum_{0\le v<R(x)}\bigl(B(v)+1\bigr)\min\Bigl(1,\frac{6x+2}{v}\Bigr)\ \le\ 1+\sum_{0\le v<R(x)}\bigl(B(v)+1\bigr),
\end{equation}
where the term $v=0$ is read as $0$. Consequently a function bounding packings on all winning prefixes exists if and only if a function bounding packings on all prefixes exists.
\end{theorem}

The direction is ``bound on winning prefixes $\Rightarrow$ bound on all prefixes''; the converse is trivial. The proof below gives the sharper sum over $v\in\Ostar$; the formal sum runs over all $v<R(x)$. The equivalence is formalized as an existence statement. That the transferred bound is computable when $B$ is, is evident from~\eqref{eq:transfer} but is not a formal theorem; and \cref{thm:transfer} does not provide any $B$.

\begin{proof}
\emph{Step 1: the sources at one endpoint.} Fix $q\ge1$ such that $y=z_q$ is not periodic under $U$, and put $v_m=X_m(y)$ for $1\le m\le q$ and $F_q=\{v_1,\dots,v_q\}$. The $v_m$ are distinct, since otherwise one integer would reach $y$ at two depths and $y$ would be periodic. Let $\ell(u)=\log(1+1/(3u))$ and let $E_m(y)$ be the largest value of $\sum\ell$ over the inputs of a unit history of depth $m$ ending at $y$; by~\eqref{eq:gain} it is attained by the winner. Removing the first step of the winner at depth $m$ gives a history of depth $m-1$, so $E_m(y)-E_{m-1}(y)\le\ell(v_m)$. The prefix $z_0,\dots,z_q$ is itself a history of depth $q$ ending at $y$. Hence
\begin{equation}\label{eq:mass}
\sum_{v\in F_q}\frac1v\ \ge\ \sum_{m=1}^q\ell(v_m)\ \ge\ E_q(y)\ \ge\ \ell(x)\ \ge\ \frac1{3x+1},
\end{equation}
using $\ell(v)\le1/(3v)$ and $\log(1+w)\ge w/(1+w)$.

\emph{Step 2: few small sources.} We show $\#\{v\in F_q:v<32^j\}\le4\cdot31^j$ for $j\ge0$. We use two standard facts: the parity vector $(T^iu\bmod2)_{i<k}$ determines $u\bmod2^k$ and every vector occurs~\cite{Terras1976,Lagarias1985}, so $\sum_{0\le u<2^k}2^{o_k(u)}=3^k$; and $2^sT^sv\le3^{o_s(v)}(v+2^s-1)$, by induction on $s$. Split the $v\in F_q$ with $v<32^j=2^{5j}$ into three classes. Those with $o_{5j}(v)\ge3j$ are determined by their parity vectors of length $5j$, so there are at most $3^{5j}2^{-3j}=(243/8)^j\le31^j$ of them. Those equal to $v_m$ with $m<3j$ are fewer than $3j$. For the remaining ones, $v=v_m$ with $m\ge3j$ and $o_{5j}(v)<3j$; the point $U^{3j}v$ equals $T^sv$ with $o_s(v)=3j$ and hence $s>5j$, so $U^{3j}v\le3^{3j}(v/2^s+1)<2\cdot27^j$. Given $w=U^{3j}v$, the start $v$ is the winner at depth $3j$ for $w$, because it wins at the longer length $m$ (\cref{lem:lost}); so there are fewer than $2\cdot27^j$ such $v$. In total $31^j+3j+2\cdot27^j\le4\cdot31^j$.

\emph{Step 3: truncation.} Summing Step~2 over the shells $[32^r,32^{r+1})$ with $r\ge J=J(x)$,
\[
\sum_{v\in F_q,\ v\ge R(x)}\frac1v\le\sum_{r\ge J}\frac{4\cdot31^{r+1}}{32^r}=3968\Bigl(\frac{31}{32}\Bigr)^{J}<\frac{3968}{7936(3x+1)}=\frac1{2(3x+1)},
\]
since $(31/32)^{32}\le1/2$ and $2^{1+\floor{\log_2N}}>N$. With~\eqref{eq:mass}, $\sum_{v\in F_q,\,v<R(x)}(6x+2)/v\ge1$, and truncating each term at $1$ keeps the sum at least $1$:
\begin{equation}\label{eq:fee}
\sum_{v\in F_q,\ v<R(x)}\min\Bigl(1,\frac{6x+2}{v}\Bigr)\ge1 .
\end{equation}

\emph{Step 4: multiplicity.} Let $[p_1,q_1),\dots,[p_k,q_k)$ be a packing of a prefix, ordered in time, and first consider the segments whose right end $z_{q_j}$ is not periodic. Apply~\eqref{eq:fee} to each of them and add. Suppose $v$ lies in $F_{q_j}$ for $r$ of these indices, the first with right end $q$ at depth $m$ and the last with right end $q'$ at depth $m'$. Following the history of $v$ to $z_q$ and then the orbit of $x$ to $z_{q'}$ reaches $z_{q'}$ at depth $m+q'-q$; as $z_{q'}$ is not periodic, $m'=m+q'-q$, and the winning history of $v$ of depth $m'$ passes through $z_q,\dots,z_{q'}$. It therefore contains the last $r-1$ of these segments, which lose there as well. Hence $r-1\le D_{m'}(v)\le B(v)$.

\emph{Step 5: cycles.} Under the hypothesis, $D_*(v)<\infty$ for every $v$, and by \cref{cor:loopall} every segment whose left end is periodic wins. Once a right end is periodic, all later points are periodic, so at most one segment of the packing has a periodic right end. Adding $1$ for it gives~\eqref{eq:transfer} with the sum over $v\in\Ostar$, which is at most the displayed sum. The last assertion follows from $D_n\le k$ on winning prefixes.
\end{proof}

\begin{theorem}[orbit-level equivalence; paper, reviewed]\label{thm:orbit}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $D_*(x)<\infty$ for every $x\in\Ostar$.
\item For every $x\in\Ostar$ there is $N$ such that every segment $[p,q)$ of the orbit of $x$ with $N\le p<q$ wins.
\end{enumerate}
\end{theorem}

\begin{proof}
(i)$\Rightarrow$(ii). Put $B=D_*$. By \cref{thm:transfer} there is $G(x)$ bounding every packing of every prefix of the orbit of $x$. If (ii) failed for $x$, we could choose losing segments $[p_1,q_1)$, $[p_2,q_2)$ with $p_2\ge q_1$, and so on, and obtain $G(x)+1$ disjoint losing segments in one prefix.
(ii)$\Rightarrow$(i). Every losing segment of a prefix of the orbit of $x$ starts before $N$, and disjoint segments have distinct left ends, so $D_n(x)\le N$ for every $n$.
\end{proof}

The equivalence gives no time at which the all-winning tail starts. We also record the formal statements about ``phase sources'' used in \cref{sec:consequences}. A \emph{line of stride $r$} is a sequence $Y_0,Y_1,\dots$ in $\Ostar$ with $U^{r(j-i)}Y_i=Y_j$ for $i\le j$ (Lean \decl{Phase.Line r Y}).

\begin{proposition}[Lean]\label{prop:phase}
(Declarations \decl{Phase.Line.permanent}, \decl{Phase.eventually_clear}, \decl{Phase.eventually_no_single}.)
Let $(Y_j)$ be a line of stride $r\ge1$ such that the $T$-orbit of $Y_0$ is not eventually periodic.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item There are $x\in\Ostar$ and $i_0$ such that $x$ wins at length $rj$ with endpoint $Y_j$, that is $X_{rj}(Y_j)=x$, for every $j\ge i_0$.
\item Under LocalBound there is $N$ such that for all $N\le i\le j$ the start $Y_i$ wins at length $r(j-i)$ with endpoint $Y_j$. Under S1 there is $N$ such that for $j\ge N$ the passage from $Y_j$ to $Y_{j+1}$ contains no single-step loss.
\end{enumerate}
\end{proposition}

In (a), $x$ reaches $Y_{i_0}$ after exactly $ri_0$ odd steps, so its orbit follows the line from then on. The formal proof of (a) shows, by the argument of Steps~1--3 above applied to the inputs of a single winning history, that every winning history ending at some $Y_j$ passes through a point below a bound depending only on $Y_0$; a point used by infinitely many of these winners is then shared, and uniqueness of winners with \cref{lem:lost} gives a single source.

% =====================================================================
\section{Known cycles}\label{sec:cycle}

\begin{theorem}[Lean \decl{Phase.stable_loop}, \decl{Phase.finite_test}, \decl{Phase.failed_test}]\label{thm:cycle}
Let $y\in\Ostar$ with $U^py=y$ for some $p>0$, let $S$ be the clock of these $p$ steps, let $b\ge0$ with $3y\le2^b$, and put $K_0=6y(p+b+4)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item There is $x$ with $X_{pk}(y)=x$ for every $k\ge K_0$.
\item For every $k\ge K_0$: $y$ wins at length $pk$ if and only if $y$ wins at every length.
\item If $y$ does not win at length $pK$ for some $K\ge K_0$, then there is $x\ne y$ that reaches $y$ in $pK$ odd steps, wins at every length, and has $D_{pK(1+j)}(x)\ge j$ for every $j\ge0$. In particular $D_*(x)=\infty$.
\end{enumerate}
\end{theorem}

In (c) the formal statement \decl{Phase.failed_test} provides $x$, its wins at the lengths $pK(1+j)$ and the packings; that $x$ wins at every length then follows from \cref{lem:lost} and is not part of the formal statement.

\begin{proof}
Let $\rho=2^S/3^p$, the gain of one turn around the cycle. By~\eqref{eq:gain} it is a product of $p$ factors greater than $1$, one of which is $1+1/(3y)$; with $A=3y$ we get $\rho\ge1+1/A$ and $\rho^A\ge2$.

Consider a history of depth $pk$ ending at $y$ and its point $w$ exactly $p$ steps before the end. If $w$ is periodic then $w=y$, because $U^pw=y=U^py$ and $U$ is injective on the cycle. Otherwise the history up to $w$ has distinct inputs (a repetition would make $w$ periodic); the $i$-th smallest of them is at least $i$, so by~\eqref{eq:gain} this part has gain at most $\prod_{i\le pk-p}(1+1/i)\le pk+1$, and the last $p$ steps contribute at most $2^p$. The history that turns $k$ times around the cycle from $y$ has gain $\rho^k$.

Put $t=p+b+4$, so $K_0=2At$. From $2^t\ge t^2$, $p\le t$ and $A\le2^b$,
\[
(pK_0+1)2^p=(2pAt+1)2^p\le2^{t+b+p+1}+2^p<2^{2t}\le\rho^{K_0}.
\]
For $k\ge K_0\ge A$ we have $(p(k+1)+1)/(pk+1)<1+1/k\le1+1/A\le\rho$, so by induction $\rho^k>(pk+1)2^p$ for all $k\ge K_0$. Hence for $k\ge K_0$ the winner at depth $pk$ passes through $y$ exactly $p$ steps before the end; its part before that point is a history of depth $p(k-1)$ to $y$, which must be the winner there. Thus $X_{pk}(y)=X_{p(k-1)}(y)$ for $k\ge K_0$, which gives (a).

(b) If $y$ wins at length $pk$ with $k\ge K_0$, then $x=y$ in (a), and $y$ wins at every length by \cref{lem:lost}; the converse is trivial.
(c) Let $x=X_{pK}(y)\ne y$. By (a), $x$ wins at every length $pK(1+j)$, hence at every length by \cref{lem:lost}, and its orbit from step $pK$ on turns around the cycle. The $j$ segments $[pKi,pK(i+1))$, $1\le i\le j$, go from $y$ to $y$ in $pK$ steps and lose because $X_{pK}(y)\ne y$.
\end{proof}

\begin{corollary}[Lean \decl{Phase.loop_all}]\label{cor:loopall}
Under LocalBound, every start on a cycle of $U$ wins at every length.
\end{corollary}

\begin{proof}
Otherwise \cref{thm:cycle}(b),(c) give a start $x$ with $D_*(x)=\infty$.
\end{proof}

A whole cycle must be tested point by point. The only known cycle of $U$ on $\Ostar$ is the fixed point $1$, which passes the test; \cref{thm:cycle} excludes no cycle, and a nontrivial cycle all of whose points win at every length is compatible with everything in this note.

% =====================================================================
\section{Certificates}\label{sec:certificates}

Each certificate below is a Lean theorem. It proves the winning property with tables of layer-wise lower bounds checked by kernel evaluation (\decl{tableSound}), and the greedy cuts with explicit witnesses; the formal statement \decl{Exact n x y s k l} asserts that $x$ wins at length $n$ with endpoint $y$ and clock $s$, that the greedy selection has $k$ cuts and weight $l$, and that no packing is larger than $k$. All values were recomputed by an independent program written from the definitions (\cref{sec:repro}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$x$ & $n$ & $y=z_n$ & $S_n$ & $D_n$ & $L_n$ & Lean\\
\midrule
$59$ & $4$ & $19$ & $8$ & $1$ & $2$ & \decl{First.result}\\
$52805161$ & $12$ & $1672675$ & $24$ & $1$ & $4$ & \decl{Hidden.result}\\
$77146111$ & $15$ & $16495025$ & $26$ & $3$ & $6$ & \decl{Triple.result}\\
$703$ & $49$ & $4465$ & $75$ & $5$ & $10$ & \decl{Short.result}\\
$14089159$ & $203$ & $369569$ & $327$ & $25$ & $52$ & \decl{Wide.result}\\
$156977263$ & $256$ & $16504781$ & $409$ & $35$ & $82$ & \decl{Record.result}\\
$11032960566198271$ & $29$ & $2690101464644317$ & $48$ & $1$ & $8$ & \decl{Before.result}\\
$11032960566198271$ & $30$ & $1008788049241619$ & $51$ & $2$ & $6$ & \decl{After.result}\\
\bottomrule
\end{tabular}
\caption{Winning prefixes with exact greedy data. All declarations are in the namespace \texttt{PermanentPacking.Certificate}.}
\label{tab:certs}
\end{table}

\begin{theorem}[Lean; declarations as indicated]\label{thm:certs}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The data of \cref{tab:certs} hold.
\item $703<2^{10}$ (\decl{Short.fails}), so $x=703$ violates $2^{L_n(x)}\le x$ at the winning length $49$; the five single-step losses at the left ends $18,19,34,43,48$ are certified by \decl{Small.witness} and \decl{Small.numerical}. Every unit $x<703$ satisfies $2^{L_n(x)}\le x$ at every length $n$ at which it wins (\decl{Minimality.least}).
\item $(156977263+1)^{257}<2^{200\cdot35}$ and $(156977263+1)^3<2^{82}$ (\decl{Record.bounds}).
\item $14089159$ has $25$ single-step losses at its winning length $203$, and $(14089159+1)^{21}<2^{20\cdot25}$ (\decl{Large.witness}, \decl{Large.numerical}).
\item For $u=294752878613$, whose prefixes of lengths $24$ and $25$ do not win (a computation, \cref{sec:repro}; not part of the formal statements), the greedy selection has $(k,L)=(1,18)$ at length $24$ and $(2,6)$ at length $25$ (\decl{DropLeft.result}, \decl{DropRight.result}).
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:refute}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The strengthening $2^{L_n(x)}\le x$ of problem~P fails, and $703$ is the least unit for which it fails.
\item If P holds with constant $C$, then $C\ge35/\log_2156977264=1.28553\ldots>257/200$. The bound $L_*(x)\le3h(x)$ fails, and $L_*(x)\le2h(x)$ already fails at $14089159$.
\item The weight $L_n$ is not monotone along winning lengths ($L_{29}=8$, $L_{30}=6$ for $11032960566198271$), so the largest weight cannot be read off from the last winning length; along non-winning prefixes the greedy weight can drop by $12$ in one step.
\item At $52805161$ every one of the $12$ single steps wins while the segment $[8,12)$ loses, so single-step losses do not detect all losses. At $77146111$ the last three single steps all lose.
\end{enumerate}
\end{corollary}

\begin{proof}
(a)--(c) follow from \cref{thm:certs} and \cref{tab:certs}. In (d), the greedy cut $[8,12)$ and $(D,L)=(1,4)$ are part of \decl{Hidden.result}; that each single step wins is a direct check of $e_i=a_{\min}(z_{i+1})$ for $i<12$ by \cref{def:loss}, which we did by computation and which is not part of the formal statement. The three single-step losses of $77146111$ are its greedy cuts $[12,13)$, $[13,14)$, $[14,15)$.
\end{proof}

These certificates refute strengthened forms only. Whether $D_*$ and $L_*$ are $O(h)$ remains open. A general construction of starts with arbitrarily many losses, all single steps winning, has only an unreviewed paper proof and is not stated here.

\begin{remark}[a finite sweep; computation, single run]\label{rem:sweep}
A program run over all $91{,}625{,}968{,}981$ units $x<2^{38}$ and all their winning lengths reported that $156977263$ is the only start with $200D_n(x)>257\log_2(x+1)$ or $L_n(x)>3\log_2(x+1)$. This is the output of a single implementation (a screening by upper bounds followed by exact recomputation), run once by the agent that produced the results; no second implementation has rerun it, and it is not a certificate. Its programs and summary logs are in the supplement (\cref{sec:repro}). Sweeps with independent programs cover much smaller ranges: all $x<3000$ with $1\le n\le60$ (\cref{sec:repro}); there \file{note_checks.py} found no winning pair with $200D_n(x)>257h(x)$, $L_n(x)>3h(x)$ or even $L_n(x)>2h(x)$.
\end{remark}

% =====================================================================
\section{Finite windows do not certify permanent behaviour}\label{sec:splicing}

Write an exponent word $a_1a_2\cdots a_n$ for the history $u_0,\dots,u_n$ with $e(u_{i-1})=a_i$. We use the blocks
\[
\mathtt 1:\ 2u_1=3u_0+1,\qquad \mathtt{12}:\ 8u_2=9u_0+5,\qquad W=\mathtt{111213}:\ 512u_6=729u_0+745,
\]
where the displayed identity relates the first and last points of the block, and the seven-step blocks
\[
A=\mathtt{1121141}:\ 2048u_7=2187u_0+3475,\qquad B=\mathtt{1121114}:\ 2048u_7=2187u_0+2579 .
\]
These constants follow by composing the steps; for instance $W$ has clock $9$ and $512u_6=729u_0+(243\cdot1+81\cdot2+27\cdot4+9\cdot8+3\cdot32+1\cdot64)=729u_0+745$.

\begin{lemma}[realisation]\label{lem:realise}
For every finite word $a_1\cdots a_n$ of positive integers with sum $S$, the odd $x$ with $e(U^{i-1}x)=a_i$ for $1\le i\le n$ form one residue class modulo $2^{S+1}$, and this class contains elements of $\Ostar$.
\end{lemma}

\begin{proof}
For $n=0$ the class is that of $1$ modulo $2$. For $n\ge1$, the odd $x$ with $e(x)=a_1$ form one class $c$ modulo $2^{a_1+1}$, and for $x=c+2^{a_1+1}m$ we have $U(x)=(3c+1)/2^{a_1}+6m$. By induction the admissible values of $U(x)$ form one odd class $r$ modulo $2^{S-a_1+1}$, and $(3c+1)/2^{a_1}+6m\equiv r$ is equivalent to one condition on $m$ modulo $2^{S-a_1}$, because $3$ is invertible. This gives one class of $x$ modulo $2^{S+1}$; adding the condition $3\nmid x$ by the Chinese remainder theorem gives units, and all later points are units automatically. This is the exact-exponent form of the parity-vector correspondence~\cite{Terras1976,Lagarias1985}.
\end{proof}

\begin{theorem}[free splicing; Lean \decl{Tiling.Tiles.exactCost}, \decl{PermanentPacking.optimal}, \decl{PermanentPacking.prependTwo}]\label{thm:tiles}
Let $w$ be any finite concatenation of the blocks $\mathtt1$, $\mathtt{12}$ and $W$, with $n$ odd steps and clock $s$, and with $k$ blocks $W$. Every realisation $x\in\Ostar$ of $w$ wins at length $n$ with $D_n(x)=k$ and $L_n(x)=2k$. Moreover every walk of the same depth ending at the same point, in the wider class of sequences with $2^{a_i}v_{i+1}=3v_i+1$, $a_i\ge1$, has clock at least $s$ and cost at least $x/2^s$; the same optimality holds for $\mathtt2w$.
\end{theorem}

Realisations exist by \cref{lem:realise}. The words in $\{\mathtt1,\mathtt{12}\}^*$ and their variants $\mathtt2w$ are exactly the words over $\{1,2\}$ without adjacent $2$s; the words in $\{\mathtt1,\mathtt{12}\}^*$ are the case $k=0$. \litcheck{The case $k=0$, including the variant $\mathtt2w$ and the fact that every subsegment wins (so $D_n=L_n=0$), follows from Weaver's block lemma~\cite[Lemma~1]{rStation1} and the proof of~\cite[Thm.~2]{rStation1}: there every other inverse path of positive odd integers from the same endpoint has source $2^\delta x+c$ with clock excess $\delta\ge0$ and $c\ge0$, so its cost is $x/2^s+c/2^{s+\delta}\ge x/2^s$; and every factor of a word without adjacent $2$s has none either.} The exponent $3$ in each block $W$ is a single-step loss: from $2u_5=3u_4+1$ and $8u_6=3u_5+1$ we get $u_5\equiv2\pmod3$ and $u_5\equiv13\pmod{16}$, so $(2u_6-1)/3=(u_5-1)/4\in\Ostar$ and $a_{\min}(u_6)=1<3$.

The formal proof of optimality propagates backwards, block by block, the invariant that every competing walk $(v,b)$ from the same endpoint satisfies $b=s+d$ with $d\ge0$ and $2^dx\le v\le2^d(x+5)-5$; one finite lemma handles each block type. \litcheck{For the blocks $\mathtt1$ and $\mathtt{12}$ this invariant is~\cite[Lemma~1]{rStation1}.} The exact count $D=k$, $L=2k$ is also formal. The exact count for $\mathtt2w$ has only a paper proof.

\begin{theorem}[seven-step splicing; Lean]\label{thm:seven}
(Lean declarations: \decl{PermanentPacking.Seven.block} and \decl{Seven.Chain.exactCost}.)
For every $M\ge0$ and every word $w$ of length $M$ over $\{A,B\}$, every realisation $x\in\Ostar$ of $w$ with endpoint $y$ satisfies $X_{7M}(y)=x$, $V_{7M}(y)=11M$, $D_{7M}(x)=M$ and $L_{7M}(x)=2M$.
\end{theorem}

The unique exponent $4$ in each block is a single-step loss. Here the invariant is $2^dx\le v$ and $v+17\le2^d(x+25)$ (\decl{PermanentPacking.Seven.Cone}).

\begin{theorem}[embedding; Lean]\label{thm:embed}
(Declarations \decl{PermanentPacking.Padding.optimal}, \decl{PermanentPacking.Padding.reset}, \decl{freeLower}.)
Let $w=a_1\cdots a_m$ be any finite word of positive integers and $A(w)=\sum(a_i-1)$. For $J\ge5(A(w)+2)$ and $N\ge5(A(w)+1)$ put $R(w)=\mathtt1^J\,\mathtt2\,\mathtt1^N w$. Every realisation in $\Ostar$ of a finite concatenation of blocks $\mathtt1$, $\mathtt{12}$, $W$ and words $R(w)$ (each with its own $w$, $J$, $N$) wins at its length, against the same wider class of walks as in \cref{thm:tiles}.
\end{theorem}

The word $w$ need not win, and its exponents are unbounded. The loss counts of these realisations have only a paper proof.

\begin{remark}[quantifiers]
In \cref{thm:tiles,thm:seven,thm:embed} each finite word has its own realising starts, which grow with the word; the theorems give no infinite realisation, and finite realisations of longer and longer words do not combine into one. What they show is that no condition on a bounded window of exponents, nor on block frequencies, can decide permanent winning or bound $D$: the gaps between consecutive losses can be chosen arbitrarily subject to being at least six steps, and arbitrarily long loss-free stretches occur. In particular problem~P, even if true, says nothing about tails that win all of their subsegments (there $D\equiv0$), so it cannot by itself exclude divergent orbits or nontrivial cycles.
\end{remark}

\litcheck{As stated above, the case $k=0$ of \cref{thm:tiles} is due to Weaver~\cite[Lemma~1 and proof of Thm.~2]{rStation1}. His Theorem~2 also gives, for these words, statements that \cref{thm:tiles} does not contain: the realisation is the unique least positive odd source at that depth, it has the least clock, and every other source is at least $2x+1$ when the first exponent is $1$. The following were not found in the sources checked on 2027-01-03: the splicing with the block $W$ and the exact counts $D=k$, $L=2k$; the seven-step blocks of \cref{thm:seven}; the embedding theorem \cref{thm:embed}; the clause on the wider class of walks with $2^{a_i}v_{i+1}=3v_i+1$, $a_i\ge1$; and the formal proofs.}

% =====================================================================
\section{Two unconditional bounds}\label{sec:DK}

Let $b(x)=1+\floor{\log_2x}$ be the bit length. Both theorems in this section have paper proofs only, checked line by line by one independent reader.

\subsection{An explicit exceptional set}
For an odd $u$ with $j=b(u)$ put $m(u)=o_j(u)$, the number of odd inputs among the first $j$ steps of $T$. Call $u$ a \emph{hit} if $100(m(u)+2)>63j$. Starting from $u_0=x$, run the following procedure: if $u_r$ is a hit, stop; otherwise put $u_{r+1}=U^{m(u_r)}(u_r)$. Let $M(x)$ be the total number of odd steps $\sum_r m(u_r)$ taken before stopping, so that the procedure stops at $z_{M(x)}$. Define
\[
\mathcal E=\{x\in\Ostar:\ x \text{ wins at length } M(x)\}.
\]

\begin{theorem}[paper, reviewed]\label{thm:D}
The procedure stops for every $x$, and $M(x)<441\,b(x)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $x\in\Ostar\setminus\mathcal E$, every length $n$ at which $x$ wins satisfies $n<441\,b(x)$, and $D_n(x)<221\,b(x)$, $L_n(x)<442\,b(x)$.
\item Every permanent winner lies in $\mathcal E$; in particular $1\in\mathcal E$.
\item $\mathcal E$ is decidable, and for every $b\ge1$, $\#\bigl(\mathcal E\cap[1,2^b)\bigr)\le7(441b+1)\,2^{0.951b}$.
\end{enumerate}
\end{theorem}

The bound in (c) is smaller than $2^b$ exactly for $b\ge414$; for smaller $b$ it says nothing. In the accessible range $\mathcal E$ is not small: $1940$ of the $2731$ units below $2^{13}$ lie in $\mathcal E$. The theorem says nothing about an individual start in $\mathcal E$, and all permanent winners are there.

\begin{proof}
\emph{One round.} Let $u$ be odd and not a hit, $j=b(u)$, $m=m(u)$. Then $m\ge1$ because $u$ is odd, and $m\le0.63j-2$. After the $m$-th odd input among the first $j$ steps of $T$ only halvings occur before step $j$; the point $U^mu$ is reached at step $j$ or later, after further halvings, so $U^mu\le T^ju$. By the inequality $2^sT^sv\le3^{o_s(v)}(v+2^s-1)$ with $s=j$ and $u<2^j$,
\[
U^mu\le T^ju<2\cdot3^m\le\tfrac29\,3^{0.63j}=\tfrac29\,3^{441j/700}<\tfrac29\,2^{699j/700},
\]
using $3^{441}<2^{699}$. Hence $\log_2U^mu<699j/700-2$ and $b(U^mu)<\frac{699}{700}j$.

\emph{Termination and length.} The bit lengths $j_r=b(u_r)$ decrease strictly, so the procedure stops; it stops at the latest at $u=1$, which is a hit. Since $j_r\le(699/700)^rb(x)$ and $m(u_r)\le0.63j_r$ for non-hits,
$M(x)<0.63\,b(x)\sum_{r\ge0}(699/700)^r=441\,b(x)$.

(a) If $x\notin\mathcal E$, then $x$ loses at length $M(x)$, hence at every larger length (\cref{lem:lost}), so every winning length satisfies $n<M(x)<441b(x)$. By \cref{lem:adjacent}(c), $S_n\le2n+\log_2x$, so by \cref{thm:cut}, $L_n\le S_n-n\le n+\log_2x<442\,b(x)$ and $D_n\le L_n/2<221\,b(x)$.

(b) A permanent winner wins at length $M(x)$. For $x=1$ the procedure stops at once, $M(1)=0$, and every start wins at length $0$.

(c) Decidability: $M(x)$ is computed by the procedure, and whether $x$ wins at a given length is decidable, for instance by the layer recursion of \cref{lem:adjacent}(b), which determines $X_k(y)$ from $X_{k-1}(y)$ and finitely many candidates: $\delta=V_k(y)-V_{k-1}(y)\in[4-3k,4]$ by \cref{lem:adjacent}(b),(c), and for each such $\delta$ the inequality $3u<2^\delta X_{k-1}(y)$ leaves finitely many $u$. For counting, let $x\in\mathcal E$ with $x<2^b$, and let $u=z_{M(x)}$ be the hit where the procedure stops. Then $b(u)\le b(x)\le b$, $M(x)<441b$, and $x=X_{M(x)}(u)$ is determined by the pair $(M(x),u)$. The number of $u<2^j$ with $m(u)>0.63j-2$ equals the number of binary words of length $j$ with more than $0.63j-2$ ones, because parity vectors of length $j$ correspond bijectively to residues modulo $2^j$. With $\lambda=63/37$,
\[
\sum_{m>0.63j-2}\binom jm\le\sum_{m}\binom jm\lambda^{m-0.63j+2}=\lambda^2\Bigl(\frac{1+\lambda}{\lambda^{0.63}}\Bigr)^j=\Bigl(\frac{63}{37}\Bigr)^2\Bigl(\frac{100}{63^{0.63}37^{0.37}}\Bigr)^j<3\cdot2^{0.951j},
\]
since $(63/37)^2<3$ and $100^{1000}<63^{630}\,37^{370}\,2^{951}$. Summing over $1\le j\le b$ and using $3/(1-2^{-0.951})<7$, at most $7\cdot2^{0.951b}$ hits have bit length at most $b$. With at most $441b+1$ values of $M(x)$, (c) follows.
\end{proof}

The final count is below $2^b$ exactly when $7(441b+1)<2^{0.049b}$, which holds at $b=414$ and fails at $b=413$. \litcheck{For Wang's record starts, a density-zero statement with exponent $\theta=H_2(\log_32)\approx0.94996$, sharper than our $0.951$, is proved in~\cite[Thms.~1.1--1.2]{Wang2026Records}.}

\subsection{A rank condition}
Fix $x\in\Ostar$ and a length $n$ at which $x$ wins; put $R_i=2^{S_i}$ for $0\le i\le n$ and $h=h(x)=\log_2(x+1)$. For $1\le r\le n$ let $\mathcal H(n,r)=(R_{i+j})_{0\le i\le n-r,\ 0\le j\le r}$.

\begin{theorem}[paper, reviewed]\label{thm:K}
If the columns of $\mathcal H(n,r)$ are linearly dependent over $\Q$ for some integer $r$ with $1\le r\le\min(n,h/19)$, then
\[
n<h+17r\qquad\text{and}\qquad n+2D_n(x)<h+21r .
\]
Consequently $D_n(x)<\frac{40}{57}h$ and $L_n(x)<\frac{55}{19}h$.
\end{theorem}

The hypothesis $19r\le h$ can hold only if $x\ge2^{19}-1$, so the theorem has no content for smaller $x$. It does not assume that the inputs are distinct, and it applies to orbits that enter a cycle. Its contrapositive says that a sequence of winning prefixes with $D_n/h\to\infty$ would have all these matrices of full column rank; together with \cref{thm:D}, such a sequence would have to lie eventually in $\mathcal E$.

\begin{proof}
The consequences: from $n+2D_n<h+21r\le40h/19$ and $D_n\le n$ we get $3D_n<40h/19$; and $L_n\le n+\log_2x<2h+17r\le55h/19$ by \cref{thm:cut} and \cref{lem:adjacent}(c).

If $n<3r$, both inequalities hold trivially, since $D_n\le n$ and $h\ge19r$. Assume $n\ge3r$. Put $Z_i=R_iz_i$. Then
\[
Z_{i+1}=3Z_i+R_i,\qquad R_i\le Z_i\le4^ix\qquad(0\le i\le n),
\]
the first from $2^{e_i}z_{i+1}=3z_i+1$, the second because $R_i\le Z_i$ gives $Z_{i+1}\le4Z_i$ and $Z_0=x$. Since every prefix of $[0,n)$ wins (\cref{lem:lost}), \cref{lem:adjacent}(c) gives $i\le S_i\le4i$ for $0\le i\le n$. For a polynomial $G=\sum G_iX^i$ and a sequence $(Q_i)$ write $(GQ)_j=\sum_iG_iQ_{j+i}$.

\emph{Step 1: an integer relation with small coefficients.} Take a nonzero rational column relation and remove its $a$ leading and $b$ trailing zero coefficients; we get a recurrence of order $t=r-a-b\ge1$ with nonzero extreme coefficients ($t=0$ is impossible because $R_i>0$), valid on $R_a,\dots,R_{n-b}$. Extend this segment uniquely in both directions by the recurrence to a two-sided sequence $\tilde R$. If $(G\tilde R)_j=0$ for $t$ consecutive $j$, then $G\tilde R=0$ identically, since $G\tilde R$ satisfies the same recurrence.

Let $K=2^{3a+10t}$ and consider the $K^{2t}$ vectors $(w_0,\dots,w_{2t-1})\in\{0,\dots,K-1\}^{2t}$. For $0\le j<t$ record the integer $\sum_{i<2t}w_iR_{a+j+i}/R_{a+j}$. The largest index used is $a+3t-2\le n-b$, because $a+b+3t-2\le3r-2<n$, so only true values $R_i$ occur. As $S$ increases by at least $1$ at each step, the $j$-th recorded integer lies in $[0,2K\,2^{S_{a+j+2t-1}-S_{a+j}})$, and $S_{a+j+2t-1}-S_{a+j}\le3(a+j)+8t-4$; so it takes at most $K\,2^{3a+3j+8t-3}$ values, and the $t$-tuple at most
\[
K^t\,2^{t(3a+\frac{19}2t-\frac92)}<K^{2t}
\]
values. Two distinct vectors give the same tuple; their difference $G\ne0$ has $\deg G<2t$, $(G\tilde R)_{a+j}=(GR)_{a+j}=0$ for $0\le j<t$, hence $G\tilde R=0$, and $\|G\|_1\le2tK\le2^{3a+11t}$.

\emph{Step 2: removing the root $3$.} Suppose, for contradiction, that
\begin{equation}\label{eq:Kassume}
S_{n-2r}>\log_2x+15r .
\end{equation}
If $G=(X-3)F$, then $F$ has integer coefficients and, expanding $1/(X-3)=-\frac13\sum_{k\ge0}(X/3)^k$, $\|F\|_1\le\|G\|_1/2$. The sequence $c_i=(F\tilde R)_i$ satisfies $c_{i+1}=3c_i$ for all $i$. For $a\le i\le n-b-\deg F$ it involves only true values, and $i_1=n-b-\deg F\ge n-b-2t+2\ge n-2r$. Every $R_{i_1+k}$ is divisible by $2^{S_{n-2r}}$, so $2^{S_{n-2r}}$ divides $c_{i_1}=3^{i_1-a}c_a$ and hence $c_a$. But
\[
|c_a|\le\|F\|_1\max_{k\le\deg F}R_{a+k}\le2^{3a+11t}\,4^{a+2t}x\le2^{15r}x<2^{S_{n-2r}}
\]
by~\eqref{eq:Kassume}, so $c_a=0$, the geometric sequence $c$ vanishes, and $F\tilde R=0$. Repeating, we may assume $G(3)\ne0$, with $G\tilde R=0$, $\deg G<2t$ and $\|G\|_1\le2^{3a+11t}$.

\emph{Step 3: the same argument for $Z$.} Let $c_i=(GZ)_i$ for $a\le i\le i_2=n-b-\deg G$. Since $Z_{i+1}=3Z_i+R_i$ and $(GR)_i=0$ in this range, $c_{i+1}=3c_i$. Again $i_2\ge n-2r$, every $Z_{i_2+k}$ is divisible by $2^{S_{n-2r}}$, and $|c_a|\le2^{3a+11t}4^{a+2t-1}x<2^{S_{n-2r}}$; hence $(GZ)_a=0$. Now substitute $Z_j=3^jx+\sum_{v<j}3^{j-1-v}R_v$ and $R_v\le16^v$:
\[
x\le3^a|G(3)|\,x=\Bigl|\sum_kG_k\sum_{v<a+k}3^{a+k-1-v}R_v\Bigr|\le2^{3a+11t}\max_{j\le a+2t-1}\frac{16^j-3^j}{13}<2^{7a+19t-7}\le2^{19r-7}.
\]
But $h\ge19r$ means $x\ge2^{19r}-1$, a contradiction. Hence $S_{n-2r}\le\log_2x+15r$.

\emph{Step 4: conclusion.} From $n-2r\le S_{n-2r}$ we get $n<h+17r$. In a largest packing of $[0,n)$, at most $2r$ segments have right end greater than $n-2r$, because right ends are distinct; the others form a packing of the winning prefix $[0,n-2r)$, so by \cref{thm:cut} there are at most $(S_{n-2r}-(n-2r))/2$ of them. Thus $2D_n\le4r+S_{n-2r}-n+2r\le\log_2x+21r-n$.
\end{proof}

\litcheck{The method and the shape of the conclusion are partly covered by~\cite[Thms.~1.1, 1.4, 1.5, Cor.~1.6]{Wang2026Hankel}, which uses different matrices (states or weighted parity words) and no loss count, by~\cite{rStation106}, and by~\cite[Thm.~3]{rStation482}, a finite rank test for the Hankel matrix of the multipliers $3^{-q_j}$ in shortcut time, again without a loss count.}

% =====================================================================
\section{One-directional consequences for fractional parts}\label{sec:consequences}

For real $u$ let $\fr u$ be the fractional part and $\dist u$ the distance to the nearest integer. All implications in this section go in one direction only: nothing proved here derives S1, LocalBound or~P from a solution of any of the fractional-part statements.

\begin{theorem}[Lean \decl{Phase.fromLocal}]\label{thm:fromLocal}
LocalBound implies S1.
\end{theorem}

\begin{proof}
Single-step losing segments at distinct positions are disjoint, so their number in a winning prefix is at most $D_n(x)\le D_*(x)$.
\end{proof}

\subsection{The ratio \texorpdfstring{$9/8$}{9/8}}

\begin{theorem}[Lean \decl{Nine.fromSingle}, \decl{Nine.Path.witness}, \decl{Nine.real_window}, \decl{Nine.band}]\label{thm:nine}
Assume S1. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item there are no positive integers $g_0,g_1,\dots$ with $8g_{i+1}=9g_i+\varepsilon_i$ and $\varepsilon_i\in\{0,1\}$ for all $i$;
\item every real $\xi$ with $\dist{\xi(9/8)^n}\le1/9$ for all $n\ge0$ is $0$; hence every $\xi\ne0$ has $\dist{\xi(9/8)^n}>1/9$ for infinitely many $n$;
\item if $\xi>0$ and $8b-9a\le1$, $9b-8a\le2$, then $\fr{\xi(9/8)^n}\notin[a,b)$ for some $n$, hence for infinitely many $n$.
\end{enumerate}
\end{theorem}

The passage from ``some $n$'' to ``infinitely many $n$'' is by applying the statement to $\xi(9/8)^N$. The interval $[0,1/8)$ satisfies the conditions of (c).

\begin{proof}[Proof of (a)]
Let $(g_i,\varepsilon_i)$ be such a sequence. Then $g_{i+1}>g_i$, so $g_i\ge i+1$. The sequence $\varepsilon$ is not eventually constant: $\varepsilon_i=0$ for $i\ge N$ would make $8^m\mid g_N$ for all $m$, and $\varepsilon_i=1$ for $i\ge N$ would give $8(g_{i+1}+1)=9(g_i+1)$ and $8^m\mid g_N+1$ for all $m$. Hence $(\varepsilon_i,\varepsilon_{i+1})=(0,1)$ for infinitely many $i$.

Put $Y_i=5(g_{i+1}-1)/2^{\varepsilon_{i+1}}$. From $8g_{i+1}=9g_i+\varepsilon_i$ we get $g_{i+1}\equiv-\varepsilon_{i+1}\pmod8$ when applied at the next index, so $g_{i+1}-1\equiv7$ or $6\pmod8$ according as $\varepsilon_{i+1}=0$ or $1$, and $Y_i$ is an odd positive integer; and $g_{i+1}\equiv2\varepsilon_i\pmod3$, so $Y_i\not\equiv0\pmod3$. A direct computation gives
\[
2^{\,3+\varepsilon_{i+2}-\varepsilon_{i+1}}\,Y_{i+1}=9Y_i+5 .
\]
An identity $2^{1+k}Y'=9Y+5$ with $k\ge1$ and $Y,Y'\in\Ostar$ means that $Y\to Y'$ is a history of two odd steps with exponents $1$ and $k$, through $u=(3Y+1)/2$. So $(Y_i)$ is a line of stride $2$, and $Y_i>i$, so the orbit of $Y_0$ is not eventually periodic. When $(\varepsilon_{i+1},\varepsilon_{i+2})=(0,1)$ we have $k=3$, and the step from $u$ to $Y_{i+1}$ loses to the parent $(u-1)/4$, which lies in $\Ostar$: since $2u=3Y_i+1$ we have $u\equiv2\pmod3$, so $3u+1\equiv7\pmod9$, $Y_{i+1}\equiv2\pmod9$ and $a_{\min}(Y_{i+1})=1$ by~\eqref{eq:legal}; this parent reaches $Y_{i+1}$ with exponent $1$: this is a single-step loss, and it occurs for infinitely many $i$. By \cref{prop:phase}(a) a fixed start $x$ wins at length $2j$ with endpoint $Y_j$ for all large $j$, and its orbit follows the line; so the winning prefixes of $x$ contain unboundedly many single-step losses, contradicting S1.
\end{proof}

For (b), the formal proof encodes the nearest integers of $\xi(9/8)^n$, for $\xi>1$, into a sequence as in (a); the case $0<\xi\le1$ reduces to it through $\xi(9/8)^N>1$, and $\xi<0$ through $-\xi$. Part (c) is proved in the same way. Only the implications are ours.

\litcheck{\emph{Attribution.} Question~A (window $1/9$) of El~Jaouhari~\cite{ElJaouhari368} asks whether $0$ is the only $\zeta$ with $\dist{\zeta(9/8)^n}\le1/9$ for all $n\ge0$; \cite{ElJaouhari368} notes the equivalence with the form ``for all sufficiently large $n$'', and~\cite{rStation399} calls the question open. Thus the conclusion of (b) is exactly a positive answer to Question~A, and the conclusion of (a) is the positive-integer half of the second form in~\cite[Thm.~1]{ElJaouhari368}. Equivalently, (a) says that the map $x\mapsto\lceil9x/8\rceil$, iterated while $x\equiv0,7\pmod8$, stops from every positive integer; in the wording of~\cite[\S3]{AEV2025} and~\cite{rStation399}, this is the case $q=8$ of an example in the termination question of Dubickas and Mossinghoff~\cite{DM2009}. The case $[a,b)=[0,1/8)$ of (c) is the instance $p/q=9/8$ of~\cite[Conj.~1.4]{AEV2025}, which states that for coprime $p>q>1$ with $p<q^2$ no $x>0$ has $\fr{x(p/q)^n}\in[0,1/q)$ for all $n$; Dubickas and Mossinghoff~\cite{DM2009} had conjectured this earlier for $q<p<q(q-1)$ (see~\cite[\S3]{AEV2025}). \cite[Prop.~5]{ElJaouhari368} already derives a positive answer to Question~A from the absence of one type of divergent $3x+1$ orbit, and~\cite[Thm.~2]{ElJaouhari368} proves the window statement for windows below $p/(p^2+q^2)=9/145$. Unconditionally, $\fr{\xi(p/q)^n}$ cannot stay in an interval of length less than $1/p$~\cite[Thm.~1.4]{FLP1995}, nor in a closed arc of length exactly $1/p$ when $p<q^2$~\cite[Thm.~1]{Dubickas2009}. This is too short for (b) and for the case $[0,1/8)$ of (c), but it already gives the conclusion of (c), without S1, for every interval with $b-a\le1/9$. The conditions of (c) allow $b-a$ up to $3/17$, attained at $[7/17,10/17)$, so (c) goes beyond known results only for $1/9<b-a\le3/17$.}

\subsection{The ratio \texorpdfstring{$2187/2048$}{2187/2048}}

\begin{theorem}[Lean \decl{Three.arc}, \decl{Seven.real_window}]\label{thm:three}
Assume S1. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item for every $k\ge1$, every $\xi>0$ and every closed arc $I$ of $\R/\Z$ of length less than $3/(2187^k+2048^k)$, the point $\xi(2187/2048)^{ki}$ lies outside $I$ modulo $1$ for infinitely many $i$;
\item every real $\xi$ with $\dist{\xi(2187/2048)^n}\le1/2187$ for all $n\ge0$ is $0$.
\end{enumerate}
\end{theorem}

The formal proofs follow the pattern of \cref{thm:nine}: a point staying in the window yields, through its nearest integers, an infinite orbit in the positive integers of an affine recursion with ratio $2187/2048=3^7/2^{11}$, and such orbits are excluded under S1 (\decl{Three.grouped_impossible} for (a), \decl{Seven.ceil_law} for (b)). \litcheck{For $1\le k\le10$ one has $1/2048^k<3/(2187^k+2048^k)$, so (a) contains the instances $p/q=(2187/2048)^k$, $1\le k\le10$, of~\cite[Conj.~1.4]{AEV2025} (our reading). Unconditionally, (a) holds for arcs of length at most $1/2187^k$~\cite[Thm.~1]{Dubickas2009} (for arcs of length less than $1/2187^k$ not containing $0$ already by~\cite[Thm.~1.4]{FLP1995}), so (a) goes beyond known results only for lengths in $(1/2187^k,\,3/(2187^k+2048^k))$; for arcs centred at an integer, \cite[Thm.~2]{ElJaouhari368} applied to $p/q=(2187/2048)^k$ excludes lengths below $2p/(p^2+q^2)$, which lies in this range. Part (b) is the analogue of Question~A for $2187/2048$; we found no source that poses it, and the window $p/(p^2+q^2)\approx2.44\times10^{-4}$ reached by~\cite[Thm.~2]{ElJaouhari368} is below $1/2187$.} The versions with equality in the length condition and with $\xi<0$ in (a) have only paper proofs.

\subsection{The ratio \texorpdfstring{$19683/8192$}{19683/8192}}
Put $\nu(i)=1903+2048i$. By the block identities, if $8192j=19683i+10693-\epsilon$ with $\epsilon\in\{0,1\}$ and $\nu(i)\in\Ostar$, then $\nu(j)\in\Ostar$ and $\nu(i)$ reaches $\nu(j)$ through the nine-step block $W\,\mathtt{12}\,\mathtt1$ (if $\epsilon=0$) or $W\,\mathtt1\,\mathtt{12}$ (if $\epsilon=1$), of clock $13$. Given $i$, at most one $j$ qualifies. Call $i$ \emph{infinite} if this continues forever from $i$, and say the family is \emph{bounded} if for every $i$ with $\nu(i)\in\Ostar$ the number of consecutive qualifying steps from $i$ is finite. Note $19683=3^9$, $8192=2^{13}$ and $11491=19683-8192$.

\begin{theorem}[Lean]\label{thm:ribbon}
(Declarations \decl{Ribbon.fromLocal}, \decl{Ribbon.stop_iff}, \decl{Ribbon.arc_iff}, \decl{Ribbon.arcObstruction}.)
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item LocalBound implies that the family is bounded.
\item The family is bounded if and only if no $i$ is infinite.
\item The family is bounded if and only if there is no $\xi>0$ with $\fr{\xi(19683/8192)^i}\in[10692/11491,\,10693/11491]$ for all $i\ge0$.
\item Consequently LocalBound implies that no such $\xi$ exists.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of (a)]
A run of $m$ qualifying steps from $i$ is a realisation, starting at $\nu(i)$, of a concatenation of blocks $\mathtt1$, $\mathtt{12}$, $W$ containing $m$ blocks $W$. By \cref{thm:tiles}, $\nu(i)$ wins at length $9m$ with $D_{9m}(\nu(i))=m$. LocalBound at $\nu(i)$ bounds $m$.
\end{proof}

The premise here is LocalBound, not S1: the formal count uses packings, and a version from S1, counting the single-step loss in each block $W$, has only a paper proof. Part (c) is an equivalence on this two-block subfamily; it is not a reduction of problem~P. \litcheck{The band in (c) is not of the form $[0,1/q)$, so it is not an instance of~\cite[Conj.~1.4]{AEV2025}, and we found no source that poses it. It is a question of the type studied for the sets $Z_{p/q}(s,s+t)$ of reals $\xi>0$ with $s\le\fr{\xi(p/q)^n}<s+t$ for all $n\ge0$~\cite{FLP1995,Bugeaud2004,Dubickas2009,Kwon2015}, with $p/q=3^9/2^{13}$ and $t=1/11491$ in the range $1/p<t<1/q$. Intervals of length less than $1/p$ are excluded by~\cite[Thm.~1.4]{FLP1995}, and closed arcs of length exactly $1/p$ by~\cite[Thm.~1]{Dubickas2009} (here $p<q^2$); the results of~\cite{Bugeaud2004,Kwon2015} concern only the length $1/p$. Since $t\le1/q$ and $(p-q)s=10692$ is an integer, \cite[Thm.~1.1]{FLP1995} applies and shows that the set of such $\xi$ has at most one element in each interval $[m,m+1)$ and $O(X^{1/13})$ elements below $X$; it does not decide whether the set is empty. We found no result that settles the band.}

% =====================================================================
\section{Two partly checked remarks}\label{sec:remarks}

\begin{remark}[source swap; checked for $k\le3$]\label{rem:E}
The following statement has a paper proof that has \emph{not} been independently reviewed for general $k$. For every $k\ge0$ put $n=16+13k$ and $W_k=35+21k$; then there is an arithmetic progression of starts $t$ such that, with $x=48t+1$ and $p=64t+1$, all three are units, $p$ is the parent of $x$ with the least legal exponent, and
\[
D_*(t)=1,\ L_*(t)=2;\qquad D_*(x)=3k+1,\ L_*(x)=6k+2;\qquad D_*(p)=3k,\ L_*(p)=6k,
\]
with longest winning lengths $n+1$, $n$, $n$; at the last common endpoint $y=z_n$ of $x$ one has $(X_n(y),V_n(y))=(x,W_k)$ and $(X_{n+1}(y),V_{n+1}(y))=(t,W_k-4)$, so the winner switches only once, at the end. If true in general, it shows that $D_*(x)$ cannot be controlled by $D_*$ and $L_*$ of the last replacing source plus a constant. What has been checked independently: the instances $k\le3$, including the winner data at $y$, further members of the progressions for $k\le2$, and the finite closed-set certificate used in the proof (the forward closure of $55{,}870$ seeds plus seven more under an auxiliary map has exactly $780{,}347$ points, the largest $304{,}185{,}047{,}212$, and avoids the target set). In the construction, $t=(B+2^{21k+26}\delta)/g$ with $g=502829$, $B=4873925$ and an odd integer $\delta\ge3$ divisible by $3$; hence every member of the family has $x=48t+1>2^{21k+14}$ and $D_*(x)=3k+1<\tfrac17\log_2x$, so the family is not a counterexample to~P. For the least members, $\log_2x\approx44.9$, $64.6$, $84.3$ for $k=0,1,2$. \litcheck{The nearest statement we found is~\cite[Lemma~1]{rStation370}, for the minimal-weight objective of~\cite{rStation370}.}
\end{remark}

\begin{remark}[a positive rational control]\label{rem:rational}
Let $\mathcal R=\{u/5:u>0,\ \gcd(u,6)=1\}$ and extend $U$ to $\mathcal R$ by $U(r)=(3r+1)/2^{v_2(3r+1)}$; on numerators this is $u\mapsto(3u+5)/2^{v_2(3u+5)}$, and winners, losses, $D$ and $L$ are defined within $\mathcal R$ as before. The orbit of $7/5$ has numerators
\[
7\xrightarrow{1}13\xrightarrow{2}11\xrightarrow{1}19\xrightarrow{1}31\xrightarrow{1}49\xrightarrow{3}19,
\]
and then repeats the cycle $19,31,49$. Each step $49\to19$ loses to $11\to19$, since $11/2<49/8$. In this model, $7/5$ wins every prefix and $D_{3+3k}=k$, $L_{3+3k}=2k$. The computations were recomputed independently for $k\le40$, and the proof (a comparison of normalised gains around the cycle with those of all competing histories) was read by the independent reviewer, who did not re-derive every inequality; it is not formalized. \emph{This is a positive rational start, not a positive integer counterexample, and it does not refute~P}: it shows that positivity, the local unit conditions and the optimal comparison alone do not give pointwise finiteness, so integrality must enter any proof. Integer starts in one residue class realising the same exponent words have $D_{3+3k}=k$ and $L_{3+3k}=2k$; this was checked for three such starts for each $k\le8$. Every positive integer realising the word $121(113)^k$ satisfies $5x\equiv7\pmod{2^{5k+5}}$, hence $x>2^{5k+5}/5$ and $k<\tfrac15\log_2x$, consistent with a logarithmic bound.
\end{remark}

% =====================================================================
\section{Open problems}\label{sec:open}

The following remain open. We know of no implication from any of them, or from the results above, to the Collatz conjecture, and none of this note settles it.
\begin{enumerate}[label=\textup{(O\arabic*)},leftmargin=3em]
\item Problem~P: is $D_*(x)\le Ch(x)$ for an absolute constant $C$? By \cref{cor:refute}, $C>257/200$ would be needed.
\item Is there a computable function $F$ with $D_*(x)\le F(x)$ for every $x\in\Ostar$?
\item Is $L_*(x)=O(h(x))$? By \cref{cor:refute}, the constant would have to exceed $3$.
\item Pointwise finiteness (LocalBound): is $D_*(x)<\infty$ for every $x$? Equivalently (\cref{thm:orbit}), is every orbit eventually all-winning?
\item Condition S1: is the number of single-step losses in the winning prefixes of each $x$ bounded?
\item The three fractional-part statements of \cref{thm:nine}(b), \cref{thm:three}(a) and \cref{thm:ribbon}(d): whether a real $\xi$ with the respective property exists. The first is Question~A of~\cite{ElJaouhari368}, a known open problem; the second contains instances of~\cite[Conj.~1.4]{AEV2025}; the results we found settle it only for arcs of length at most $1/2187^k$ and for arcs centred at an integer of length less than $2p/(p^2+q^2)$, where $p=2187^k$ and $q=2048^k$~\cite[Thm.~2]{ElJaouhari368}. For the third we found no source that poses it; its length $1/11491$ lies strictly between $1/19683$ and $1/8192$, a range that, as far as we found, the results on the sets $Z_{p/q}(s,s+t)$~\cite{FLP1995,Bugeaud2004,Dubickas2009,Kwon2015} do not settle; for this band~\cite[Thm.~1.1]{FLP1995} gives only that the set is countable, with $O(X^{1/13})$ elements below $X$.
\end{enumerate}
Even if P were proved, one would still have to exclude divergent orbits and orbits that enter a cycle other than $\{1\}$. Under P every orbit eventually wins all of its subsegments (\cref{thm:orbit}); on such a tail $D\equiv0$, and nothing here decides whether the tail is the fixed point $1$. In particular a nontrivial cycle all of whose points win at every length is not excluded (\cref{thm:cycle}).

% =====================================================================
\section{Formal proofs, programs and reproducibility}\label{sec:repro}

\subsection{Lean}
The Lean sources are in \file{lean/permanent_optimality/} of the release (Zenodo version~2.0, \url{https://doi.org/10.5281/zenodo.25935824}). The package has $84$ modules: $74$ modules written for this development and $10$ supporting modules (\file{Coverage/}), byte-identical copies of files of the formalization accompanying~\cite{NiZenodo2026}, which are imported only by the leaf module \file{Separation.lean} (a linear-forms bound \decl{PermanentPacking.Clock.separation} not used here). The declarations cited in this note are listed in \cref{tab:lean}; unless a namespace is shown, they are in \texttt{PermanentPacking.Certificate}.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}@{}}
\caption{Formal statements and their Lean declarations.}\label{tab:lean}\\
\toprule
Statement & Declarations & Module\\
\midrule
\endfirsthead
\toprule
Statement & Declarations & Module\\
\midrule
\endhead
\bottomrule
\endfoot
Definitions & \decl{Unit}, \decl{History}, \decl{Lower}; \decl{Worse}, \decl{Pack}, \decl{Clear}; \decl{Greedy}, \decl{Exact} & \file{Champion}; \file{Packing}; \file{Greedy}\\
\Cref{prop:winner} (existence), \cref{lem:adjacent}(a) & \decl{existsBest}, \decl{adjacent} & \file{Optimum}\\
\Cref{prop:greedy} & \decl{Greedy.canonical} & \file{Canonical}\\
\Cref{thm:cut} & \decl{cutArithmetic}, \decl{cutPrefix}, \decl{Greedy.bounds} & \file{Charges}\\
\Cref{thm:product} (outer) & \decl{Greedy.height}, \decl{Greedy.center} & \file{Height}\\
\Cref{thm:transfer} & \decl{Phase.WinnerCap.weighted}, \decl{Phase.WinnerCap.general}, \decl{Phase.cap_equivalence} & \file{LayerTransfer}\\
\Cref{prop:phase} & \decl{Phase.Line.permanent}; \decl{Phase.eventually_clear}, \decl{Phase.eventually_no_single} & \file{Stability}; \file{Pointwise}\\
\Cref{thm:cycle}, \cref{cor:loopall} & \decl{Phase.stable_loop}, \decl{Phase.loop_all}; \decl{Phase.finite_test}, \decl{Phase.failed_test} & \file{Circular}; \file{LoopCheck}\\
\Cref{thm:certs} & \decl{First.result}, \decl{Hidden.result}, \decl{Triple.result}, \decl{Short.result}, \decl{Short.fails}, \decl{Small.witness}, \decl{Small.numerical}, \decl{Minimality.least}, \decl{Wide.result}, \decl{Large.witness}, \decl{Large.numerical}, \decl{Record.result}, \decl{Record.bounds}, \decl{Before.result}, \decl{After.result}, \decl{DropLeft.result}, \decl{DropRight.result} & modules of the same names; \file{Least}\\
\Cref{thm:tiles} & \decl{Tiling.Tiles.exactCost}; \decl{PermanentPacking.optimal}, \decl{PermanentPacking.prependTwo} & \file{Tiling}; \file{Language}\\
\Cref{thm:seven} & \decl{Seven.Chain.exactCost}; \decl{PermanentPacking.Seven.block} & \file{SevenLaw}; \file{Seven}\\
\Cref{thm:embed} & \decl{PermanentPacking.Padding.optimal}, \decl{PermanentPacking.Padding.reset}, \decl{freeLower} & \file{Free}, \file{Reset}, \file{Optimum}\\
\Cref{thm:fromLocal} & \decl{Phase.fromLocal} & \file{Pointwise}\\
\Cref{thm:nine} & \decl{Nine.fromSingle}, \decl{Nine.Path.witness}; \decl{Nine.real_window}; \decl{Nine.band} & \file{Nine}; \file{NineWindow}; \file{NineBand}\\
\Cref{thm:three} & \decl{Three.arc}; \decl{Seven.real_window} & \file{ThreeArc}; \file{SevenWindow}\\
\Cref{thm:ribbon} & \decl{Ribbon.fromLocal}, \decl{Ribbon.stop_iff}; \decl{Ribbon.arc_iff}, \decl{Ribbon.arcObstruction} & \file{Ribbon}; \file{Arc}\\
\end{longtable}

The independent rebuild used Lean~4.36.0 (commit \texttt{611c117}) and Mathlib at commit \texttt{fc4f59e}. Each module was compiled with \texttt{lean -o} in topological order, single-threaded, with \texttt{-DautoImplicit=false}. An audit of all $7443$ constants in the namespaces \texttt{PermanentPacking} and \texttt{Coverage} found only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} and no use of \texttt{sorryAx}; of the $139$ declarations whose axioms the rebuild printed one by one, twelve, among them the numerical lemmas \decl{Short.fails}, \decl{Small.numerical}, \decl{Large.numerical} and \decl{Record.bounds}, use \texttt{propext} only. The kernel replay with \texttt{leanchecker} (non-fresh mode: the declarations of each module are re-added to the kernel, imports are loaded from compiled files) passed for all $84$ modules. The released package consists of the same $84$ module files, unchanged, with an added audit file \file{Audit.lean}. Another reviewer, not one of the two named in \cref{sec:status} and with no part in the work (this reviewer wrote \file{Audit.lean}), copied it to an empty directory and rebuilt it there in the same way: all $84$ modules compiled, \file{Audit.lean} found every declaration of \cref{tab:lean} in the module listed there, using no axioms beyond the three above, and found these axioms and no \texttt{sorryAx} among all $7443$ constants, and the \texttt{leanchecker} replay passed for all $84$ modules. Not done: a fresh replay, a check with an independent kernel, and a build with \texttt{lake}. Build instructions, for \texttt{lake} and for a module-by-module build against a local Mathlib, are in \file{lean/permanent_optimality/README.md}.

\subsection{Programs}
The directory \file{supplement/permanent_note/} (Zenodo version~2.0, \url{https://doi.org/10.5281/zenodo.25935824}) contains the programs of the independent review, written from the definitions alone, in Python~3 without external packages, with their outputs:
\begin{itemize}[leftmargin=2em]
\item \file{packing.py} computes winners by the layer recursion of \cref{lem:adjacent}, with each candidate checked by forward iteration, and the greedy selection and a dynamic-programming maximum packing (\texttt{python3 -I packing.py 156977263 256}); \file{bruteforce_check.py} and \file{exhaustive_small.py} compare it with unpruned inverse enumeration on small cases ($672$ and $105$ endpoint--depth pairs, no mismatch);
\item \file{certs_all.py} recomputes \cref{tab:certs}, \cref{thm:certs}(e) and the minimality of $703$ (every unit below $704$ other than $1$ loses within $600$ odd steps, so all of its winning lengths are examined); \file{product_check.py} checks \cref{thm:cut,thm:product} on all $6667$ winning pairs with $x<3000$, $1\le n\le60$, and on the seven rows of \cref{tab:certs} other than $(52805161,12)$; it prints $6674=6667+7$ checks, and since the rows $(59,4)$ and $(703,49)$ also lie in the swept range, $6672$ distinct pairs are checked; \file{note_checks.py} repeats the numerical claims of this note ($42$ checks) and sweeps the same range of pairs;
\item \file{theorem_d_check.py} checks the numerical constants of \cref{thm:D} and counts $\mathcal E$ below $2^{13}$;
\item \file{theorem_e_check.py}, \file{theorem_e_lifts.py} and \file{theorem_e_closedset.py} check \cref{rem:E} for $k\le3$, several lifts, and the closed-set certificate;
\item \file{rational_check.py}, \file{rational_bruteforce.py} and \file{rational_integer_lifts.py} check \cref{rem:rational}.
\end{itemize}
Each program runs in a few seconds. The original programs and summary logs of the single run reported in \cref{rem:sweep} are in \file{supplement/permanent_note/original/}, with instructions for a full rerun (about $45$ minutes); they were not rerun for this release, and no second implementation has rerun the sweep.

% =====================================================================
\section*{Statements and declarations}

\emph{Use of AI systems.} Generative AI systems assisted with the proofs, implemented the code and the Lean formalization, and drafted this manuscript: OpenAI's GPT-6.3 Astra and Anthropic's Claude models. The independent reviews and checks described in Section~1.3 and \cref{sec:repro} were carried out by separate AI agents, not by human referees. The author has read parts of the proofs. No AI system is an author.

\emph{Competing interests.} The author declares no competing interests.

\emph{Data and code availability.} The Lean sources and the programs are in the release described in \cref{sec:repro} (Zenodo version~2.0, \url{https://doi.org/10.5281/zenodo.25935824}; GitHub tag \texttt{v2.0}). This note is released under the Creative Commons Attribution 4.0 International licence (CC~BY~4.0); the Lean sources and programs written for this project are released under the Apache License~2.0, and the reused \file{Coverage/} modules are distributed under the same licence in the same repository.

\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{2pt plus 1pt}
\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}